\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\title{Simple Continued Fractions, Convergents, and Best Rational Approximation: A Self-Contained Lean~4 Formalization}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{ContinuedFractions.lean}, namespace \texttt{ContinuedFractions}, 2{,}640 lines) establishing the core arithmetic and Diophantine approximation theory of simple continued fractions over $\mathbb{Z}$. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) the alternating sign and integer absolute-value helpers together with a self-contained extended Euclidean Bezout identity and Euclid's lemma; (ii) convergent pairs $(p_k, q_k)$, exact second-order recurrences, the $2 \times 2$ continuant matrix representation, the Euler--Cassini determinant identity $p_k q_{k-1} - p_{k-1} q_k = (-1)^{k-1}$, the skip-$1$ determinant identity $p_{k+2} q_k - p_k q_{k+2} = (-1)^k a_{k+2}$, and pairwise coprimality of $(p_k, q_k)$, $(q_{k+1}, q_k)$, and $(p_{k+1}, p_k)$; (iii) positivity, monotonicity, strict monotonicity from index~$1$, and the Fibonacci lower bound $F_{k+1} \le q_k$; (iv) right-to-left evaluation \texttt{evalCF}, exact equivalence with $(p_k, q_k)$, matrix tail composition, the canonical Euclidean algorithm \texttt{euclidCF} recovering reduced fractions, uniqueness of canonical finite simple continued fractions, and the twin non-canonical representation $[a_0; \ldots, a_n] = [a_0; \ldots, a_n - 1, 1]$; (v) strict alternating monotonicity of even and odd convergents and bracketing of the represented rational $p_n / q_n$ in division-free integer form; (vi) the exact tail-error identity $p_n q_k - p_k q_n = (-1)^k t_Q$, strict approximation bounds $|p_n / q_n - p_k / q_k| < 1 / (q_k q_{k+1})$ ($k + 1 < n$) with matching lower bounds, the exact consecutive-error sum identity, and Vahlen's theorem on consecutive convergents; (vii) the unimodular basis decomposition, Lagrange's best rational approximation theorems of the second and first kinds, Legendre's theorem (with a general rational corollary for \texttt{euclidCF}), uniqueness of $1/(2s^2)$ approximations with fixed denominator, and the converse that every strict best approximation of the second kind ($s > 1$) is a convergent; and (viii) concrete applications including Cassini's identity, coprimality of consecutive Fibonacci numbers, Pell's equation $p_k^2 - 2 q_k^2 = (-1)^{k+1}$ for $\sqrt{2} = [1; 2, 2, \ldots]$, and the canonical expansions $43/19 = [2; 3, 1, 4]$ and $355/113 = [3; 7, 16]$ (with twin $[3; 7, 15, 1]$ and convergent $22/7$). All 44 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with \texttt{cfMat\_eq\_convs} using only \texttt{propext}).
\end{abstract}

\noindent\textbf{MSC2020:} 11A55, 11J70.\\
\textbf{Keywords:} simple continued fractions, convergents, Euclidean algorithm, Euler--Cassini identity, Vahlen's theorem, Lagrange best approximation, Legendre's theorem, Pell's equation, Lean~4 formalization.

\section{Introduction}
The theory of simple continued fractions sits at the crossroads of elementary number theory, linear algebra over $\mathrm{GL}_2(\mathbb{Z})$, and Diophantine approximation \cite{hardy2008,khinchin1964,niven1991}. Every rational number admits a canonical finite expansion produced by the Euclidean algorithm, and the resulting sequence of convergents $(p_k / q_k)$ yields alternating lower and upper bounds that solve the classical best rational approximation problem.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{ContinuedFractions.lean}, namespace \texttt{ContinuedFractions}). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. Division-free integer formulations are used throughout so that every inequality holds identically over $\mathbb{Z}$ without requiring a real or rational field library. The complete verification log and \texttt{\#print axioms} audit of 44 declarations are archived in \texttt{anc/verification.log}.

\section{Preliminaries and Arithmetic Helpers}
We define the alternating sign function $\mathrm{altSign}(n) := 1$ if $2 \mid n$ and $-1$ otherwise, proving $\mathrm{altSign}(n) = (-1)^n$ (\texttt{altSign\_eq\_pow}), $\mathrm{altSign}(n)^2 = 1$ (\texttt{altSign\_mul\_self}), and parity specializations (\texttt{altSign\_even}, \texttt{altSign\_odd}). For division-free error inequalities over $\mathbb{Z}$, we define $\mathrm{iabs}(x) := (x.\mathrm{natAbs} : \mathbb{Z})$ and prove its basic algebraic properties: nonnegativity, multiplicativity (\texttt{iabs\_mul}), sign invariance (\texttt{iabs\_altSign\_mul}), triangle inequalities (\texttt{iabs\_add\_le}, \texttt{iabs\_sub\_le}), and exact additivity for same-sign summands (\texttt{iabs\_add\_eq\_of\_same\_sign}).

Because the file has zero imports, we include a self-contained proof of Bezout's identity over $\mathbb{Z}$ by strong induction on $|b|$ using Euclidean division:
\begin{lemma}[Bezout's Identity and Euclid's Lemma]
For all $a, b \in \mathbb{Z}$, there exist $x, y \in \mathbb{Z}$ with $ax + by = \gcd(a, b)$ (\texttt{exists\_bezout\_gcd}). Consequently:
\begin{enumerate}
\item If $ax + by = 1$, then $\gcd(a, b) = 1$ (\texttt{gcd\_eq\_one\_of\_bezout}).
\item If $a \mid bc$ and $\gcd(a, b) = 1$, then $a \mid c$ (\texttt{dvd\_of\_dvd\_mul\_left\_of\_gcd\_one}).
\item If $\gcd(a, b) = \gcd(c, d) = 1$, $b, d > 0$, and $ad = cb$, then $a = c$ and $b = d$ (\texttt{eq\_of\_coprime\_cross\_mul}).
\end{enumerate}
\end{lemma}
We also define the standard Fibonacci sequence \texttt{fib} with $F_0 = 0$, $F_1 = 1$, and $F_{n+2} = F_{n+1} + F_n$, and verify $F_n > 0$ for $n > 0$ (\texttt{fib\_pos}).

\section{Convergents, Matrix Form, Determinants, and Coprimality}
Given partial quotients $a : \mathbb{N} \to \mathbb{Z}$, the convergent pair \texttt{convPair a k} $= (p_k, q_k)$ is defined jointly by
\[
(p_0, q_0) = (a_0, 1), \quad (p_1, q_1) = (a_1 a_0 + 1, a_1),
\]
\[
(p_{k+2}, q_{k+2}) = (a_{k+2} p_{k+1} + p_k,\; a_{k+2} q_{k+1} + q_k).
\]
We formalize congruence on prefixes (\texttt{convPair\_congr}, \texttt{convP\_congr}, \texttt{convQ\_congr}) and introduce the $2 \times 2$ integer matrix structure \texttt{Mat2} with multiplication, identity, vector action \texttt{Mat2.apply}, determinant \texttt{Mat2.det}, and step matrix
\[
S(x) := \begin{pmatrix} x & 1 \\ 1 & 0 \end{pmatrix} \qquad (\texttt{Mat2.step}).
\]
After proving associativity (\texttt{Mat2.mul\_assoc}), action compatibility (\texttt{Mat2.apply\_mul}), $\det(S(x)) = -1$ (\texttt{Mat2.det\_step}), and multiplicativity $\det(AB) = \det(A)\det(B)$ (\texttt{Mat2.det\_mul}), we define the matrix product $M_k := S(a_0) S(a_1) \cdots S(a_k)$ (\texttt{cfMat}).

\begin{theorem}[Matrix Form, Determinants, and Coprimality]
For any sequence $a : \mathbb{N} \to \mathbb{Z}$ and all $k \in \mathbb{N}$:
\begin{enumerate}
\item $M_{k+1} = \begin{pmatrix} p_{k+1} & p_k \\ q_{k+1} & q_k \end{pmatrix}$ (\texttt{cfMat\_eq\_convs}) and $\det(M_k) = (-1)^{k+1}$ (\texttt{cfMat\_det}).
\item \textbf{Euler--Cassini Determinant Identity:} $p_{k+1} q_k - p_k q_{k+1} = (-1)^k$ (\texttt{conv\_det}; also indexed at $k \ge 1$ in \texttt{conv\_det\_prev}).
\item \textbf{Skip-1 Determinant Identity:} $p_{k+2} q_k - p_k q_{k+2} = (-1)^k a_{k+2}$ (\texttt{conv\_det\_two}).
\item \textbf{Coprimality:} $\gcd(p_k, q_k) = 1$ (\texttt{conv\_coprime}), $\gcd(q_{k+1}, q_k) = 1$ (\texttt{convQ\_coprime}), and $\gcd(p_{k+1}, p_k) = 1$ (\texttt{convP\_coprime}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) follows by induction on $k$ matching the convergent recurrences and multiplicativity of \texttt{Mat2.det}. Part~(2) follows directly from~(1) at $k \ge 1$ (and directly for $k = 0$), and part~(3) substitutes the $(k+2)$-recurrence into~(2). Each coprimality result in~(4) extracts an explicit Bezout combination equal to $1$ by multiplying~(2) by $\mathrm{altSign}(k)$ and applying \texttt{gcd\_eq\_one\_of\_bezout}.
\end{proof}

\section{Denominator Growth and Fibonacci Lower Bound}
A sequence satisfies \texttt{ValidCFPrefix a n} if $a_j \ge 1$ for all $1 \le j \le n$ (and \texttt{ValidCF a} if $a_j \ge 1$ for all $j \ge 1$). Under \texttt{ValidCFPrefix a n}, we prove by strong induction:
\begin{itemize}
\item Positivity: $q_k > 0$ for all $k \le n$ (\texttt{convQ\_pos}).
\item Fibonacci lower bound: $F_{k+1} \le q_k$ for all $k \le n$ (\texttt{convQ\_ge\_fib}).
\item Weak monotonicity: $q_k \le q_{k+1}$ for $k + 1 \le n$ (\texttt{convQ\_le\_succ}) and $q_i \le q_j$ for $i \le j \le n$ (\texttt{convQ\_mono}).
\item Strict monotonicity from index~$1$: $q_k < q_{k+1}$ for $1 \le k$ and $k + 1 \le n$ (\texttt{convQ\_lt\_succ}), yielding $q_i < q_j$ for $1 \le i < j \le n$ (\texttt{convQ\_strictMono\_from\_one}).
\end{itemize}

\section{Finite Evaluation, Euclidean Algorithm, and Uniqueness}
We define right-to-left evaluation \texttt{evalCF : List Int -> Int x Int} by $\mathrm{evalCF}([]) = (1, 0)$, $\mathrm{evalCF}([x]) = (x, 1)$, and $\mathrm{evalCF}(x :: xs) = (x t_1 + t_2, t_1)$ for nonempty $xs$ with $(t_1, t_2) = \mathrm{evalCF}(xs)$. Using the right-associated matrix product \texttt{cfMatList} and the shift identity $S(a_0)\,M_k(a_{\cdot+1}) = M_{k+1}(a)$ (\texttt{step\_mul\_cfMat\_shift}), we establish:
\begin{itemize}
\item \texttt{evalCF\_eq\_conv}: for nonempty $xs$ of length $k + 1$, $\mathrm{evalCF}(xs) = (p_k, q_k)$ where $a = \mathrm{listCoeff}(xs)$.
\item \texttt{evalCF\_append\_conv}: for nonempty $xs, ys$ with $k = |xs| - 1$ and $t = \mathrm{evalCF}(ys)$,
\[
\mathrm{evalCF}(xs \mathbin{+\!+} ys) =
\begin{cases}
(t_1 a_0 + t_2,\; t_1) & \text{if } k = 0, \\
(t_1 p_k + t_2 p_{k-1},\; t_1 q_k + t_2 q_{k-1}) & \text{if } k \ge 1.
\end{cases}
\]
\item \texttt{evalCF\_coprime} and \texttt{evalCF\_snd\_pos}: every valid list (\texttt{ValidCFList}) evaluates to a coprime pair with strictly positive second component.
\end{itemize}

A valid list is \emph{canonical} (\texttt{CanonicalCFList}) if whenever its length is at least~$2$, its last entry is at least~$2$. The Euclidean algorithm \texttt{euclidCF num den} (for $\mathrm{den} > 0$) terminates on $\mathrm{den}.\mathrm{toNat}$ using Lean's Euclidean division $\mathrm{num} = \mathrm{den} \cdot (\mathrm{num}/\mathrm{den}) + (\mathrm{num} \bmod \mathrm{den})$.

\begin{theorem}[Existence, Uniqueness, and Twin Representation]
Let $u, v \in \mathbb{Z}$ with $v > 0$.
\begin{enumerate}
\item \texttt{euclidCF u v} is nonempty and canonical (\texttt{euclidCF\_nonempty}, \texttt{euclidCF\_canonical}).
\item Writing $(p, q) = \mathrm{evalCF}(\mathrm{euclidCF}\,u\,v)$ and $g = \gcd(u, v)$, we have $p g = u$ and $q g = v$ (\texttt{euclidCF\_eval\_mul\_gcd}). In particular, if $\gcd(u, v) = 1$, then $\mathrm{evalCF}(\mathrm{euclidCF}\,u\,v) = (u, v)$ (\texttt{euclidCF\_eval\_eq\_of\_coprime}).
\item For every canonical list $xs$, $\mathrm{euclidCF}(\mathrm{evalCF}(xs)_1, \mathrm{evalCF}(xs)_2) = xs$ (\texttt{euclidCF\_evalCF\_canonical}).
\item \textbf{Uniqueness:} If $xs$ and $ys$ are canonical and $\mathrm{evalCF}(xs)_1 \mathrm{evalCF}(ys)_2 = \mathrm{evalCF}(ys)_1 \mathrm{evalCF}(xs)_2$, then $xs = ys$ (\texttt{canonicalCF\_unique}).
\item \textbf{Twin Representation:} For any list $xs$ and $a \in \mathbb{Z}$, $\mathrm{evalCF}(xs \mathbin{+\!+} [a]) = \mathrm{evalCF}(xs \mathbin{+\!+} [a - 1, 1])$ (\texttt{evalCF\_twin\_representation}), and dually $\mathrm{evalCF}(xs \mathbin{+\!+} [b, 1]) = \mathrm{evalCF}(xs \mathbin{+\!+} [b + 1])$ (\texttt{evalCF\_collapse\_one}).
\end{enumerate}
\end{theorem}

\section{Alternating Monotonicity and Bracketing}
All rational comparisons are formulated by cross-multiplication with strictly positive denominators, supported by transitivity lemmas (\texttt{cross\_lt\_trans}, \texttt{cross\_le\_lt\_trans}, \texttt{cross\_lt\_le\_trans}). Under \texttt{ValidCFPrefix a n}:
\begin{enumerate}
\item \textbf{Even convergents strictly increase:} for even $i < j \le n$, $p_i q_j < p_j q_i$ (\texttt{conv\_even\_strictMono}), proved by induction from \texttt{conv\_det\_two\_altSign} (\texttt{conv\_even\_lt\_add\_two}).
\item \textbf{Odd convergents strictly decrease:} for odd $i < j \le n$, $p_j q_i < p_i q_j$ (\texttt{conv\_odd\_strictAnti}).
\item \textbf{Separation:} for even $i \le n$ and odd $j \le n$, $p_i q_j < p_j q_i$ (\texttt{conv\_even\_lt\_odd}).
\item \textbf{Bracketing of $p_n / q_n$:} for $k < n$, $0 < \mathrm{altSign}(k)(p_n q_k - p_k q_n)$ (\texttt{conv\_target\_sign}), so even convergents lie strictly below $p_n / q_n$ (\texttt{conv\_even\_lt\_target}), odd convergents lie strictly above (\texttt{conv\_target\_lt\_odd}), and consecutive convergents strictly bracket $p_n / q_n$ for $k + 1 < n$ (\texttt{conv\_target\_between}).
\end{enumerate}

\section{Exact Error Identity, Approximation Bounds, and Vahlen's Theorem}
For any $k < n$, slicing $[a_0, \ldots, a_n]$ into prefix $[a_0, \ldots, a_k]$ and tail $[a_{k+1}, \ldots, a_n]$ (\texttt{cfSlice}) with tail value $t = (t_P, t_Q) = \mathrm{evalCF}(\mathrm{cfSlice}\,a\,(k+1)\,(n-k))$ yields the tail decomposition \texttt{conv\_split\_tail} and tail bounds \texttt{tail\_pair\_bounds}: $t_P, t_Q > 0$, $a_{k+1} t_Q \le t_P$ (strict if $k + 1 < n$), and $t_P \le (a_{k+1} + 1) t_Q$.

\begin{theorem}[Error Identity, Bounds, and Vahlen's Theorem]
Assume \texttt{ValidCFPrefix a n}.
\begin{enumerate}
\item \textbf{Exact Error Identity:} For $k < n$, $p_n q_k - p_k q_n = (-1)^k t_Q$ (\texttt{conv\_error\_exact}), hence $|p_n q_k - p_k q_n| = t_Q$ (\texttt{conv\_iabs\_error\_eq\_tailQ}).
\item \textbf{Upper Bounds:} For $k < n$, $|p_n q_k - p_k q_n|\,q_{k+1} \le q_n$ (\texttt{conv\_error\_le}), with strict inequality $|p_n q_k - p_k q_n|\,q_{k+1} < q_n$ for all $k + 1 < n$ (\texttt{conv\_error\_lt}). When $k + 1 < n$ or $a_n \ge 2$, we obtain the strict quadratic bound $|p_n q_k - p_k q_n|\,q_k < q_n$ (\texttt{conv\_error\_lt\_sq}).
\item \textbf{Lower Bound:} For $k < n$, $q_n \le |p_n q_k - p_k q_n|\,(q_{k+1} + q_k)$ (\texttt{conv\_error\_lower}).
\item \textbf{Consecutive-Error Sum:} For $k + 1 \le n$,
\[
q_k |p_n q_{k+1} - p_{k+1} q_n| + q_{k+1} |p_n q_k - p_k q_n| = q_n \qquad (\texttt{conv\_error\_sum\_eq}).
\]
\item \textbf{Vahlen's Theorem:} For $1 \le k$ and $k + 1 \le n$, at least one of $j \in \{k, k+1\}$ satisfies
\[
2 q_j |p_n q_j - p_j q_n| < q_n \qquad (\texttt{vahlen\_consecutive\_convergents}).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) substitutes \texttt{conv\_split\_tail} into \texttt{conv\_det\_prev}. Parts~(2) and~(3) compare $q_n = t_P q_k + t_Q q_{k-1}$ with $q_{k+1} = a_{k+1} q_k + q_{k-1}$ via \texttt{tail\_pair\_bounds}. Part~(4) uses the determinant identity to obtain $q_{k+1} e_k - q_k e_{k+1} = (-1)^k q_n$ and strips alternating signs using \texttt{conv\_target\_sign}. For~(5), if both $2 q_k e_k \ge q_n$ and $2 q_{k+1} e_{k+1} \ge q_n$, multiplying by $q_{k+1}^2$ and $q_k^2$, adding, and invoking~(4) yields $q_n(q_{k+1}^2 + q_k^2) \le q_n(2 q_k q_{k+1})$, contradicting $(q_{k+1} - q_k)^2 > 0$ since $q_k < q_{k+1}$ for $k \ge 1$.
\end{proof}

\section{Best Rational Approximation and Legendre's Theorem}
Because $p_{k+1} q_k - p_k q_{k+1} = \mathrm{altSign}(k) = \pm 1$, every integer pair $(r, s)$ decomposes uniquely as $r = u p_k + v p_{k+1}$, $s = u q_k + v q_{k+1}$ with
\[
u = \mathrm{altSign}(k)(s p_{k+1} - r q_{k+1}), \qquad v = \mathrm{altSign}(k)(r q_k - s p_k)
\]
(\texttt{unimodular\_decomp}). This unimodular basis drives our division-free proofs of Lagrange's and Legendre's theorems.

\begin{theorem}[Lagrange's Best Approximation Theorems]
Assume \texttt{ValidCFPrefix a n} and $k < n$.
\begin{enumerate}
\item \textbf{Second Kind (\texttt{lagrange\_best\_approx\_second}):} For any $r, s \in \mathbb{Z}$ with $0 < s < q_{k+1}$,
\[
|p_n q_k - p_k q_n| \le |p_n s - r q_n|.
\]
Moreover, if $k + 1 < n$ and $r q_k \ne p_k s$, the inequality is strict.
\item \textbf{First Kind (\texttt{lagrange\_best\_approx\_first}):} For any $r, s \in \mathbb{Z}$ with $0 < s \le q_k$ and $r q_k \ne p_k s$, assuming either $s < q_k$ or $2|p_n q_k - p_k q_n| < q_n$ (excluding the half-integer tie at $k = 0$, e.g.\ $2/3 = [0; 1, 2]$),
\[
s |p_n q_k - p_k q_n| < q_k |p_n s - r q_n|.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
In~(1), write $p_n s - r q_n = u e_k + v e_{k+1}$. If $v = 0$, then $s = u q_k > 0$ forces $u \ge 1$ and $|u e_k| \ge |e_k|$ (and $r q_k = p_k s$). If $v \ne 0$, the constraint $0 < u q_k + v q_{k+1} < q_{k+1}$ forces $u$ and $v$ to be nonzero with opposite signs; since $e_k$ and $e_{k+1}$ have opposite signs (or $e_{k+1} = 0$), the terms $\mathrm{altSign}(k) u e_k$ and $\mathrm{altSign}(k) v e_{k+1}$ share the same sign, giving $|p_n s - r q_n| = |u|\,|e_k| + |v|\,|e_{k+1}| \ge |e_k|$ (strict whenever $e_{k+1} \ne 0$, i.e.\ $k + 1 < n$). In~(2), the case $s < q_k$ follows immediately from~(1); the case $s = q_k$ follows from the triangle inequality $q_n \le |p_k - r| q_n \le |p_n q_k - p_k q_n| + |p_n q_k - r q_n|$ together with $2|p_n q_k - p_k q_n| < q_n$.
\end{proof}

\begin{theorem}[Legendre's Theorem, Uniqueness, and Converse]
\begin{enumerate}
\item \textbf{Legendre's Theorem (\texttt{legendre\_convergent}):} Under \texttt{ValidCFPrefix a n}, if $s > 0$, $\gcd(r, s) = 1$, and $2 s |p_n s - r q_n| < q_n$, then there exists $k \le n$ such that $r = p_k$ and $s = q_k$.
\item \textbf{General Rational Form (\texttt{legendre\_of\_rat}):} For any $P, Q, r, s \in \mathbb{Z}$ with $Q, s > 0$, $\gcd(r, s) = 1$, and $2 s |P s - r Q| < Q$, the fraction $r / s$ equals a convergent of the canonical expansion \texttt{euclidCF P Q}.
\item \textbf{Fixed-Denominator Uniqueness (\texttt{approx\_half\_sq\_unique\_den}):} If $Q, s > 0$ and both $r_1, r_2 \in \mathbb{Z}$ satisfy $2 s |P s - r_i Q| < Q$, then $r_1 = r_2$.
\item \textbf{Converse (\texttt{best\_approx\_second\_is\_convergent}):} Under \texttt{ValidCFPrefix a n}, if $s > 1$, $\gcd(r, s) = 1$, and $|p_n s - r q_n| < |p_n s' - r' q_n|$ for all $r', s' \in \mathbb{Z}$ with $0 < s' < s$, then $(r, s) = (p_k, q_k)$ for some $k \le n$.
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), if $s \ge q_n$ then $2s |p_n s - r q_n| < q_n \le s$ forces $p_n s = r q_n$, hence $(r, s) = (p_n, q_n)$ by coprimality. Otherwise choose $k < n$ with $q_k \le s < q_{k+1}$ (\texttt{exists\_bracket\_convQ}). If $r q_k \ne p_k s$, the identity $q_n(r q_k - p_k s) = q_k(r q_n - p_n s) + s(p_n q_k - p_k q_n)$ and Lagrange's theorem of the second kind yield $q_n \le q_k |p_n s - r q_n| + s |p_n q_k - p_k q_n| \le 2 s |p_n s - r q_n| < q_n$, a contradiction. Thus $r q_k = p_k s$ and coprimality gives $(r, s) = (p_k, q_k)$. Part~(2) cancels $g = \gcd(P, Q)$ and invokes~(1) on \texttt{euclidCF P Q}. Part~(3) follows from the triangle inequality on $(r_1 - r_2) Q$. Part~(4) brackets $s$ between consecutive convergent denominators and rules out both $q_k < s < q_{k+1}$ (via Lagrange's second-kind bound) and $s = q_k, r \ne p_k$ (via the consecutive-error sum bound $|e_k| + |e_{k-1}| \le q_n$).
\end{proof}

\section{Concrete Applications}
We instantiate the general framework on three classical families:
\begin{enumerate}
\item \textbf{Fibonacci Numbers and Cassini's Identity:} For \texttt{onesCF} $:= (1, 1, 1, \ldots)$, we prove $p_k = F_{k+2}$ and $q_k = F_{k+1}$ (\texttt{conv\_onesCF}). The determinant identity immediately yields Cassini's identity $F_{k+3} F_{k+1} - F_{k+2}^2 = (-1)^k$ (\texttt{cassini\_identity}), and \texttt{convQ\_coprime} yields $\gcd(F_{k+2}, F_{k+1}) = 1$ (\texttt{fib\_coprime\_succ}).
\item \textbf{$\sqrt{2}$ and Pell's Equation:} For \texttt{sqrt2CF} $:= (1; 2, 2, 2, \ldots)$, we prove the coupled recurrence $p_{k+1} = p_k + 2 q_k$, $q_{k+1} = p_k + q_k$ (\texttt{sqrt2\_recurrence}) and deduce Pell's equation $p_k^2 - 2 q_k^2 = (-1)^{k+1}$ (\texttt{sqrt2\_pell}) and $|p_k^2 - 2 q_k^2| = 1$ (\texttt{sqrt2\_pell\_abs}) for all $k \in \mathbb{N}$.
\item \textbf{Exact Rational Examples:} Without \texttt{native\_decide}, we prove $\mathrm{euclidCF}\,43\,19 = [2, 3, 1, 4]$ (\texttt{example\_43\_19\_euclid}, \texttt{example\_43\_19\_eval}) and Zu Chongzhi's approximation $\mathrm{euclidCF}\,355\,113 = [3, 7, 16]$ (\texttt{example\_355\_113\_euclid}, \texttt{example\_355\_113\_eval}), along with its twin non-canonical form $\mathrm{evalCF}([3, 7, 15, 1]) = (355, 113)$ (\texttt{example\_355\_113\_twin}) and earlier convergents $(3, 1)$ and Archimedes' $(22, 7)$ (\texttt{example\_355\_113\_conv0}, \texttt{example\_355\_113\_conv1}).
\end{enumerate}

\section{Formalization and Axiom Audit}
The Lean~4.37.1 source file \texttt{ContinuedFractions.lean} (2{,}640 lines, 121{,}825 bytes) compiles cleanly with zero imports, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. The complete output of \texttt{/Users/jadenwong/.elan/bin/lean ContinuedFractions.lean} is archived in \texttt{anc/verification.log} (timestamp \texttt{2026-12-26T14:29:39Z}, Lean commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}). Table~\ref{tab:axioms} summarizes the exact \texttt{\#print axioms} counts across all 44 audited declarations.

\begin{table}[h]
\centering
\caption{Exact axiom audit summary from \texttt{anc/verification.log} (44 audited declarations).}
\label{tab:axioms}
\begin{tabular}{lr}
\toprule
Axiom footprint & Count \\
\midrule
\texttt{[propext]} & 1 \\
\texttt{[propext, Classical.choice, Quot.sound]} & 43 \\
\texttt{sorryAx} or custom axioms & 0 \\
\midrule
Total audited declarations & 44 \\
\bottomrule
\end{tabular}
\end{table}

The single declaration depending solely on \texttt{[propext]} is \texttt{cfMat\_eq\_convs}. The remaining 43 audited declarations (\texttt{altSign\_eq\_pow}, \texttt{gcd\_eq\_one\_of\_bezout}, \texttt{eq\_of\_coprime\_cross\_mul}, \texttt{Mat2.det\_mul}, \texttt{cfMat\_det}, \texttt{conv\_det}, \texttt{conv\_det\_prev}, \texttt{conv\_det\_two}, \texttt{conv\_coprime}, \texttt{convQ\_coprime}, \texttt{convP\_coprime}, \texttt{convQ\_pos}, \texttt{convQ\_ge\_fib}, \texttt{convQ\_strictMono\_from\_one}, \texttt{evalCF\_eq\_conv}, \texttt{evalCF\_append\_conv}, \texttt{euclidCF\_canonical}, \texttt{euclidCF\_eval\_mul\_gcd}, \texttt{euclidCF\_eval\_eq\_of\_coprime}, \texttt{euclidCF\_evalCF\_canonical}, \texttt{canonicalCF\_unique}, \texttt{evalCF\_twin\_representation}, \texttt{conv\_even\_strictMono}, \texttt{conv\_odd\_strictAnti}, \texttt{conv\_even\_lt\_odd}, \texttt{conv\_target\_between}, \texttt{conv\_error\_exact}, \texttt{conv\_error\_le}, \texttt{conv\_error\_lt}, \texttt{conv\_error\_lower}, \texttt{conv\_error\_sum\_eq}, \texttt{vahlen\_consecutive\_convergents}, \texttt{lagrange\_best\_approx\_second}, \texttt{lagrange\_best\_approx\_first}, \texttt{legendre\_convergent}, \texttt{legendre\_of\_rat}, \texttt{approx\_half\_sq\_unique\_den}, \texttt{best\_approx\_second\_is\_convergent}, \texttt{conv\_onesCF}, \texttt{cassini\_identity}, \texttt{fib\_coprime\_succ}, \texttt{sqrt2\_pell}, and \texttt{example\_355\_113\_euclid}) depend on \texttt{[propext, Classical.choice, Quot.sound]}.

\section*{AI Disclosure}
This manuscript and its accompanying Lean~4.37.1 formalization (\texttt{ContinuedFractions.lean}) were generated with AI assistance (Google Gemini / Antigravity) and contributed by Jaden Wong. No human authorship is claimed for the generated proof scripts or exposition. All mathematical statements and proof steps were mechanically checked by the Lean~4.37.1 kernel with zero \texttt{sorry}s, zero compiler warnings, zero \texttt{native\_decide}, and zero custom axioms; the full verification transcript is included in \texttt{anc/verification.log}.

\end{document}